\documentclass[11pt,reqno]{amsart}
\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}
\definecolor{rust}{RGB}{167,60,23}
\definecolor{ink}{RGB}{40,56,75}
\title[Variance bifurcations and gamma-flip counts]{Project Sentinel: Variance Bifurcations and\\ Exact Gamma-Flip Count Recovery}
\author{David Tarkenton}
\date{}
\hypersetup{pdfauthor={David Tarkenton},pdftitle={Project Sentinel: Variance Bifurcations and Exact Gamma-Flip Count Recovery},pdfsubject={Distinct sign changes in a signed Gaussian family}}
\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 28, 2026\par}%
}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Ei}{E_{\mathrm{i}}}
\newcommand{\Eb}{E_{\partial}}
\newcommand{\Ec}{E_{0}}
\newcommand{\Eo}{E_{*}}
\newcommand{\seg}[2]{[\![#1,#2]\!]}
\newcommand{\Z}{\mathcal Z}
\newcommand{\bd}{\mathcal B}
\newcommand{\ev}{\mathcal E}
\newcommand{\fl}{\mathcal F}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac12}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=3pt,topsep=4pt}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Even a dense set of variances can miss a sign-change count attained at a single exceptional value.
For a fixed signed Gaussian sum plus $a w^{-1/2}e^{-x^2/(2w)-w/8}$ with $a\ne0$, we characterize the variances of interior stationary zeros and give an explicit polynomial bound on the number of positive variances with such a zero or an endpoint zero.
On a bounded open interval the flip set is always finite, and its size is constant along closed segments avoiding these events; on a closed positive band with $k$ events, at most $2k+1$ representatives recover every count.
Six checkers accepted the Lean proofs, including the sharp bound of two interior events for one background term; recovery is existential, not a numerical algorithm.
\end{abstract}
\maketitle
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=7.5cm,y=1.03cm,font=\small,text=ink]
\fill[softbg] (.25,-2) rectangle (2,2);
\foreach \y in {-2,-1,0,1,2}{\draw[softborder,thin] (.25,\y)--(2,\y);\node[left=3pt] at (.25,\y) {$\y$};}
\foreach \u/\lab in {.25/{1/4},.5/{1/2},1/1,1.5/{3/2},2/2}{\draw[softborder] (\u,-2)--(\u,2);\node[below=3pt] at (\u,-2) {$\lab$};}
\node[left=3pt] at (.25,2.38) {$x$}; \node[right=4pt] at (2,-2) {$w$};
\draw[rust,line width=1.6pt] (1,-2)--(1,2);
\foreach \s in {-1,1}{
\draw[accent,line width=1.35pt] plot[domain=.25:.99,samples=61] (\x,{\s*sqrt(\x/4+\x*ln(\x)/(\x-1))}) -- (1,{\s*sqrt(1.25)}) -- plot[domain=1.01:2,samples=71] (\x,{\s*sqrt(\x/4+\x*ln(\x)/(\x-1))});
\draw[accent,line width=1pt,fill=white] (1,{\s*sqrt(1.25)}) circle[radius=2.7pt];
\fill[rust] (1,{\s*sqrt(1.25)}) circle[radius=1.2pt];}
\foreach \u in {.60,1.53}{\node[accent] at (\u,2.43) {Two flips};}
\node[rust] at (1,2.43) {No flips};
\node[fill=softbg,inner sep=3pt,anchor=west,text=rust] at (1.035,0) {$F(1,x)\equiv 0$};
\end{tikzpicture}
\caption{The cancellation example (outside Lean). For $B(x)=e^{-x^2/2}$ and $a=-e^{1/8}$, the blue curves trace the flips in $(-2,2)$ over $1/4\le w\le2$. At $w=1$ every spot on the vertical line is a zero, including both marked limits, but none is a flip.}\label{fig:hero}
\end{figure}
\section{Introduction}
A zero can cease to cross the axis, or it can leave the observation interval. Both possibilities matter when only one Gaussian changes scale. There is a third difficulty: an entire slice can vanish. Figure~\ref{fig:hero} shows why the objects to count are exceptional \emph{variances}, not the spots witnessing them.

Let $n\ge0$ be an integer. Fix real $c_i,\mu_i$, positive $t_i$ for $1\le i\le n$, a real $a\ne0$ and real $L<R$. For $w>0$ and $x\in\R$ put
\begin{equation}\label{eq:model}
 B(x)=\sum_{i=1}^n c_i e^{-(x-\mu_i)^2/(2t_i)},\qquad
 F(w,x)=B(x)+\frac{a}{\sqrt w}e^{-x^2/(2w)-w/8}.
\end{equation}
Here $x$ is centered log spot and $w$ total variance. A \emph{gamma flip} means only a strict sign change of \eqref{eq:model}. This is a self-posed problem on the real line, not a previously stated open conjecture or a claim about observed prices. We impose no genericity, separation or common sign on the background terms. Only the last term varies; we do not smooth the whole sum.
\newpage
\subsection*{Events and counts}
Write $J=(L,R)$. The flip set $\fl(w)$ consists of the $x\in J$ with $F(w,x)=0$ for which some $\varepsilon>0$ satisfies
\[
 x-\varepsilon<y<x<z<x+\varepsilon\quad\Longrightarrow\quad F(w,y)F(w,z)<0
 \qquad(y,z\in\R).
\]
Write $C(w)=\#\fl(w)$, counting distinct points. Define the following sets of positive variances:
\begin{align*}
 \Ei&=\{w>0:\exists x\in J,\ F(w,x)=F_x(w,x)=0\},\\
 \Eb&=\{w>0:F(w,L)=0\text{ or }F(w,R)=0\},\qquad E=\Ei\cup\Eb.
\end{align*}
An event need not change the count. For $B'(x)\ne0$ define $v(x)=-xB(x)/B'(x)$; for $B(x)\ne0$ and $w>0$ put
\begin{equation}\label{eq:res}
 D(x,w)=\log\frac{|B(x)|}{|a|}+\frac{\log w}{2}+\frac{x^2}{2w}+\frac w8.
\end{equation}
The two candidate sets are
\begin{align*}
 \Ec&=\{w>0:0\in J,\ B'(0)=0,\ F(w,0)=0\},\\
 \Eo&=\{w>0:\exists x\in J\setminus\{0\},\ aB(x)<0,\ B'(x)\ne0,\ w=v(x),\ D(x,w)=0\}.
\end{align*}
For nonnegative integers $m,d$ define
\begin{align}\label{eq:budgets}
 \bd(m,d)&=m+dm(m+1)+\frac{(m-1)m(m+1)}3,\\
 \ev(n)&=7+\bd(n,0)+\bd(n,1)+2\bd\bigl(n(n+1)/2,3\bigr).\notag
\end{align}
Thus $\bd(0,d)=0$. Write $\seg uv=[\min(u,v),\max(u,v)]$ and $C[A]=\{C(w):w\in A\}$.

\begin{theorem}[Variance events and recovery]\label{thm:main}
Under the hypotheses of \eqref{eq:model} the following hold.
\begin{enumerate}
\item $\Ei=\Ec\cup\Eo$.
\item $E$ is finite and $\#E\le\ev(n)$.
\item For every $w>0$, the set $\fl(w)$ is finite.
\item For all $u,v>0$, if $\seg uv\cap E=\varnothing$, then $C(u)=C(v)$.
\item For every $I=[\ell,h]$ with $0<\ell\le h$, there exists a finite $S\subseteq I$ with $\#S\le 2\#(E\cap I)+1$ such that, for each $w\in I$, some $s\in S$ satisfies
\[
 (s=w\ \text{or}\ \seg ws\cap E=\varnothing)\qquad\text{and}\qquad C(w)=C(s).
\]
Moreover, $C[I]=C[S]$.
\end{enumerate}
\end{theorem}
\begin{theorem}[One background term]\label{thm:sharp}
For all admissible data with $n=1$, $\Ei$ is finite and $\#\Ei\le2$. There exist admissible data with $n=1$ and $\#\Ei=2$.
\end{theorem}
The sharpness concerns interior events only. The general bound is not asserted optimal. In particular, the last clause of Theorem~\ref{thm:main} does not certify how to locate the events or how much precision would suffice to distinguish them.

\subsection*{Relation to earlier work}
Voorhoeve and van der Poorten~\cite{vp} bounded real zeros of polynomial-exponential sums using Wronskians. Koiran, Portier and Tavenas~\cite[Theorem~9]{kpt} give the prefix-Wronskian inequality underlying our estimate. Bonaccorsi, Hanzon and Lombardi~\cite[\S4.1]{bhl} use the same polynomial factorization in their study of zero crossings of a given mixture. Here the extra question is how many parameter values one must retain as the mixture varies. We give a self-contained distinct-zero argument, then apply it to the derivative of a scalar equation for those values.
\newpage
\section{Eliminating the variance}\label{sec:elim}
At a stationary zero we have two equations in two variables. Dividing the derivative of the moving Gaussian by the Gaussian itself removes the exponential, leaving an equation linear in $w$. At the center this equation can lose its dependence on $w$ altogether.

\subsection*{The interior split}
Set $K=F-B$ and $p=B'$. For $w>0$, $K$ is nonzero with the sign of $a$. Differentiating in spot gives
\begin{equation}\label{eq:deriv}
 F_x(w,x)=p(x)-\frac{x}{w}K(w,x),\qquad
 F_x(w,x)\big|_{F=0}=p(x)+\frac{x}{w}B(x).
\end{equation}
In fact $F(w,x)=0$ if and only if $aB(x)<0$ and $D(x,w)=0$: the sign test makes the summands opposite, and $D$ is the logarithm of $|B|/|K|$. At $x=0$ the remaining derivative condition is just $p(0)=0$. At $x\ne0$, the zero equation implies $B(x)\ne0$, so stationarity forces $p(x)\ne0$ and then $w=v(x)$. Conversely these last two conditions, with the sign and residual tests, make both expressions vanish. Restricting the spot to $J$ proves Theorem~\ref{thm:main}(i). The two sets on the right need not be disjoint.

\begin{lemma}\label{lem:fixed}
At a prescribed spot there are at most two positive variances with $F(w,x)=0$, and at most one if $x=0$. In particular $\#\Eb\le4$ and $\#\Ec\le1$, with both sets finite.
\end{lemma}
\begin{proof}
Unless $aB(x)<0$ there are no solutions. Otherwise
\begin{equation}\label{eq:partial}
 D_w(x,w)=\frac{w^2+4w-4x^2}{8w^2}.
\end{equation}
The numerator is strictly increasing on the positive axis. Three distinct roots of $D(x,\cdot)$ would force two distinct derivative zeros by Rolle's theorem. At $x=0$ the derivative is strictly positive. Apply these conclusions at $L,R$ and at the center.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=softborder,rounded corners=2pt,fill=softbg,align=center,text=ink,minimum height=1.12cm,minimum width=4.25cm},arr/.style={-{Stealth[length=2mm]},thick,accent}]
\node[box] (a) at (0,1.85) {Fixed spot\\ $D_w=0$ at most once};
\node[box] (b) at (5.1,1.85) {Off-center stationarity\\ $w=v(x)$, $D(x,v(x))=0$};
\node[box] (c) at (10.2,1.85) {Wronskian bound\\ for nonzero sums};
\node[box] (d) at (0,0) {Center and endpoints\\ $1+4$ variances at most};
\node[box] (e) at (5.1,0) {Off-center image\\ Gaps between witnesses};
\node[box] (f) at (10.2,0) {If $w\notin E$: simple roots in $J$\\ Local constancy of $C$};
\node[box,draw=accent,fill=white] (g) at (5.1,-1.85) {Finite event set $E$\\ $\#E\le\ev(n)$};
\node[box,draw=accent,fill=white] (h) at (10.2,-1.85) {All attained counts\\ $\le 2k+1$ representatives};
\foreach \i/\j in {a/d,b/e,e/g,f/h,g/h}{\draw[arr] (\i)--(\j);}
\draw[arr] (c.west)--++(-.42,0)|-(e.east);
\draw[arr] (c)--(f);\draw[arr] (d.south)|-(g.west);
\end{tikzpicture}
\caption{The Wronskian bound controls the off-center image and gives finitely many zeros on each nonzero slice. Avoiding $\Eb$ excludes endpoint roots and total cancellation; avoiding $\Ei$ makes every interior root simple. Here $k=\#(E\cap I)$.}\label{fig:arch}
\end{figure}
\subsection*{A counting principle}
The arguments for zeros and for variances in Figure~\ref{fig:arch} share a counting principle. Suppose $X\subseteq\R$, $g:X\to\R$ and a finite set $A$ meets every open interval between points of $X$ with different $g$-values. Then $g(X)$ has at most $1+\#A$ elements. Indeed, choose one preimage for each of any finitely many distinct values and sort the preimages. Consecutive pairs determine disjoint gaps, each meeting $A$. This bounds every finite subset of the image, hence the image itself. For zeros we use the identity map; for events we use $v$, which need not be injective.
\newpage
\section{Counting distinct zeros by Wronskians}\label{sec:zeros}
Write $\Z(g)=\{x\in\R:g(x)=0\}$ and $Z(g)=\#\Z(g)$ when finite.
\begin{proposition}\label{prop:zero}
If $f\not\equiv0$ is a sum of at most $m$ terms $P e^q$ with real polynomials of degrees $\deg P\le d$ and $\deg q\le2$, then $\Z(f)$ is finite and $Z(f)\le\bd(m,d)$.
\end{proposition}
\begin{proof}
Absorb $e^{q(0)}$ into each coefficient, combine equal exponents and omit zero coefficients. Thus $f=\sum_{i=1}^k f_i$ with $1\le k\le m$, where $f_i=P_i e^{q_i}$ and $q_i=\alpha_i x^2+\beta_i x$ have distinct pairs $(\alpha_i,\beta_i)$. The $f_i$ are linearly independent on every right ray. Indeed, in a nontrivial linear combination take the lexicographically largest active pair and divide by its exponential times $x^{\deg P_i}$, with $i$ its index. Its term tends to a nonzero constant. Each other exponent differs from the largest by at most $-c x$ eventually, for some $c>0$, so every other term tends to zero. Here $x^r e^{-cx}\to0$ follows from $e^{cx}\ge(cx)^{r+1}/(r+1)!$ for $x>0$ and integers $r\ge0$.

\smallskip\noindent\emph{Prefix determinants.}
Use derivative orders $0,\ldots,j-1$ as rows of a Wronskian $W$ and functions as columns. Set $W_0=1$, $W_j=W(f_1,\ldots,f_j)$ and $U_j(g)=W(f_1,\ldots,f_{j-1},g)$. Successive derivatives of $P e^q$ replace $P$ by $P'+q'P$, increasing the degree by at most one. Factoring the exponentials out of the columns gives
\[
 W_j=e^{q_1+\cdots+q_j}D_j,\qquad \deg D_j\le b_j:=jd+j(j-1)/2,
\]
since each product uses each row once. For smooth $g$ and $x$ in the closure of $\{W_{j-1}\ne0\}$ we have at $x$
\begin{equation}\label{eq:wr}
 W_j U_j(g)'-W_j'U_j(g)=W_{j-1}U_{j+1}(g).
\end{equation}
Only the last row contributes on differentiation: all other terms repeat a row. Where $W_{j-1}\ne0$, use the first $j-1$ rows of $U_{j+1}(g)$ to clear the first $j-1$ entries of its last two rows. Each entry of the remaining two by two block is the corresponding bordered minor divided by $W_{j-1}$, by expansion after elimination. The minors are $W_j,U_j(g)$ above $W_j',U_j(g)'$. Taking determinants gives \eqref{eq:wr}. For $j=1$ no elimination is needed. Continuity extends the identity to the stated closure.

No $W_j$ vanishes identically. Otherwise take the first such $j$; $j>1$ since $W_1=f_1$. Work on a ray beyond all zeros of the earlier prefixes, finite by factorization. Start with $g=f_j$, so $U_j(g)=0$. For $i=j-1,\ldots,1$, if $U_{i+1}(g)=0$ there, \eqref{eq:wr} gives $(U_i(g)/W_i)'=0$. Subtract from $g$ the resulting constant times $f_i$; the new $U_i(g)$ vanishes by linearity. Finally $g=U_1(g)=0$ on the ray although the coefficient of $f_j$ is still one, a contradiction. Hence $Z(W_j)\le b_j$. Each prefix is therefore nonzero on a dense set, so \eqref{eq:wr} now holds everywhere.

\smallskip\noindent\emph{Gaps.}
Abbreviate $U_j(f)$ to $U_j$. Then $U_1=f$ and $U_k=W_k$ since all terms but the last give repeated columns. Suppose $j<k$ and $\Z(U_{j+1})$ is finite. In a finite subset of $\Z(U_j)$ discard points where $W_j=0$. In each open gap between consecutive retained points mark a zero of $W_j$ if possible. If shared with $U_j$, this mark is a zero of $W_{j-1}U_{j+1}$ by \eqref{eq:wr}. If the gap contains no pivot zero, $U_j/W_j$ is defined on its closure and zero at both ends. Rolle gives an interior zero of $(U_j/W_j)'=W_{j-1}U_{j+1}/W_j^2$; mark it instead.

The gaps are disjoint. Discards and unshared pivots together cost at most $Z(W_j)$, as every discard is shared. Other marks cost at most $Z(W_{j-1})+Z(U_{j+1})$, even if the factors share zeros. There is at most one more retained point than gaps, so the subset has size at most
\[
 1+Z(W_j)+Z(W_{j-1})+Z(U_{j+1}).
\]
This also proves finiteness. Descending from $U_k$, each $Z(W_j)$ occurs at most twice and $Z(W_0)=0$. Summation gives the refinement
\begin{equation}\label{eq:refined}
 Z(f)\le k-1+2\sum_{j=1}^k b_j=\bd(k,d)-1.
\end{equation}
The refinement for $k$ surviving terms is outside Lean. Monotonicity of the sum gives the formal bound $\bd(m,d)$ in the proposition. The case $m=0$ is vacuous.
\end{proof}

\newpage
\section{Bounding the image of the stationary equation}\label{sec:off}
The set $\Eo$ is an image under $v$. Rather than assume that its preimage is finite, start with any finite subset of $\Eo$ and choose just one witnessing spot for each variance. We shall bound the number of gaps between these spots. If $B\equiv0$ or $p=B'\equiv0$, then $\Eo$ is empty, so suppose neither vanishes identically. This also disposes of $n=0$.

\subsection*{Two factors}
Where $xBp\ne0$, $aB<0$ and $v>0$, put $H(x)=D(x,v(x))$. On all of $\R$ define
\begin{equation}\label{eq:factors}
 N=xBB''-xp^2-Bp,\qquad M=x(B^2-4p^2)-4Bp.
\end{equation}
The first factor measures variation of the candidate variance. The second detects the stationary value of the residual with spot held fixed. Indeed, $v'=N/p^2$ by the quotient rule, and $D_x(x,v)=p/B+x/v=0$ by construction. Substituting $v=-xB/p$ gives $v^2+4v-4x^2=xM/p^2$. Hence by \eqref{eq:partial},
\begin{equation}\label{eq:hprime}
 H'(x)=D_w(x,v(x))v'(x)=\frac{M(x)}{8xB(x)^2}\,\frac{N(x)}{p(x)^2}.
\end{equation}
The differentiation of $\log|B|$ here is local, on a neighborhood of fixed sign.

\begin{lemma}\label{lem:M}
For a nonzero background, $M$ is not identically zero.
\end{lemma}
\begin{proof}
Suppose $M\equiv0$. At $x\ge1$ with $B(x)\ne0$, put $r=-p(x)/B(x)$. Then $4r^2-1=4r/x$. If $r>2$, the left side exceeds $4r$ while the right side does not. Thus $r\le2$, giving $B(2B+p)\ge0$, also true at zeros of $B$. Consequently
\[
 \frac{\dd}{\dd x}(e^{2x}B(x))^2=2e^{4x}B(x)(2B(x)+p(x))\ge0\qquad(x\ge1).
\]
But each exponential $e^{2x-(x-\mu_i)^2/(2t_i)}$ tends to zero since $t_i>0$. The nonnegative, nondecreasing square must therefore vanish on the entire ray. This contradicts Proposition~\ref{prop:zero} for $B$.
\end{proof}

\subsection*{Counting gaps}
Let $m=n(n+1)/2$. The polynomial coefficients in $B,p,B''$ have degrees at most $0,1,2$ respectively, with unchanged quadratic exponents. In each product in \eqref{eq:factors} the exponents add. Pairing $(i,j)$ with $(j,i)$ leaves at most $m$ exponentials including the diagonals, with coefficient degrees at most three even after multiplication by $x$. Further coincidences can only reduce this number.

Set $T_N=\Z(N)$ if $N\not\equiv0$, and $T_N=\varnothing$ otherwise. By Proposition~\ref{prop:zero} and Lemma~\ref{lem:M}, the finite set
\[
 A=\{0\}\cup\Z(B)\cup\Z(p)\cup T_N\cup\Z(M)
 \quad\text{has size at most}\quad 1+\bd(n,0)+\bd(n,1)+2\bd(m,3).
\]
Order the chosen spots. They are distinct since each determines its variance. If an open gap misses $A$, then $x,B,p$ are nonzero on its closure, including the two witnesses. By continuity $aB<0$ and $v>0$ throughout. If $N\equiv0$, then $v'=0$ there, contradicting distinct endpoint variances. Otherwise $H$ vanishes at the two ends, so Rolle and \eqref{eq:hprime} give a point of $T_N\cup\Z(M)$ inside, again impossible.

Thus each disjoint gap uses a different point of $A$. Every finite collection has size at most $1+\#A$, so $\Eo$ itself is finite with that bound. Adding the contributions from Lemma~\ref{lem:fixed} gives
\[
 \#E\le \underbrace{4}_{\text{endpoints}}+\underbrace{1}_{\text{center}}+
 \underbrace{2+\bd(n,0)+\bd(n,1)+2\bd(m,3)}_{\text{off-center image}}=\ev(n).
\]
The two constant units in the last term come from the cut at zero and the first chosen spot. This proves Theorem~\ref{thm:main}(ii) without counting a continuum of spots as a continuum of events.
\newpage
\section{Persistence and exact recovery}\label{sec:recovery}
\subsection*{Finiteness on every slice}
Fix $w>0$. If $F(w,\cdot)$ is nonzero as a function, Proposition~\ref{prop:zero} with $m=n+1$ and $d=0$ gives finitely many zeros, hence finitely many flips. If it vanishes identically, take $y=x-\varepsilon/2$ and $z=x+\varepsilon/2$ for any proposed $\varepsilon>0$. The product is zero, never negative. This proves Theorem~\ref{thm:main}(iii).

\begin{lemma}\label{lem:local}
The function $C$ is locally constant at every $w_0>0$ outside $E$.
\end{lemma}
\begin{proof}
Since $w_0\notin\Eb$, neither endpoint is a zero. Thus the slice is not identically zero and has only finitely many zeros in $[L,R]$, all in $J$. Since $w_0\notin\Ei$, each is simple. For each such zero $x_i$ choose a closed interval $[l_i,r_i]\subset J$ containing it in its interior, with the intervals pairwise disjoint. By joint continuity of $F_x$ in \eqref{eq:deriv} for positive variance, we can take these intervals small enough that $F_x$ retains its strict sign on each for all $w$ in a common neighborhood of $w_0$. Only finitely many neighborhoods need be intersected.

At $w_0$, strict monotonicity gives opposite signs at $l_i$ and $r_i$. These persist by continuity after another shrinking. For each nearby $w$, the intermediate value theorem and strict monotonicity now give exactly one root in each $(l_i,r_i)$. It is a flip: choose $\varepsilon$ smaller than both distances to the ends of that interval.

To exclude additional roots, use the compact set
\[
 K_0=[L,R]\setminus\bigcup_i(l_i,r_i).
\]
At each $x\in K_0$, joint continuity gives an open rectangle about $(w_0,x)$ on which $F$ never vanishes. Cover $K_0$ by finitely many of the spot intervals and intersect the associated variance intervals. For all variances in the resulting neighborhood there are no other zeros. If the original slice has no roots in $[L,R]$, the same argument uses $K_0=[L,R]$.
\end{proof}

\subsection*{Choosing representatives}
On a closed positive segment avoiding $E$, the set where $C$ equals its value at one end and its complement are relatively open by Lemma~\ref{lem:local}. Connectedness makes the complement empty. This proves Theorem~\ref{thm:main}(iv), in either order of the endpoints.

For $I=[\ell,h]$ as in part (v), write $T=E\cap I$ and $k=\#T$. Retain all of $T$. For each rank $j\in\{0,\ldots,k\}$ realized by a non-event $w\in I\setminus T$, where
\[
 j=\#\{t\in T:t<w\},
\]
retain one such point $s_j$. The resulting set $S$ has at most $k+(k+1)$ points. Two non-events of equal rank cannot have an event strictly between them: their predecessor sets would be strictly nested. Neither endpoint is an event and their segment lies in $I$, so part (iv) gives equal counts. An event represents itself. This proves the required alternative and $C[I]\subseteq C[S]$; the reverse inclusion follows from $S\subseteq I$. An event at either endpoint is retained, and if $\ell=h$ the construction gives the singleton. This completes Theorem~\ref{thm:main}.

\subsection*{A count confined to one variance}
For Figure~\ref{fig:hero}, take $w\in[1/4,2]$. At $w=1$ the terms cancel. Otherwise the logarithmic equation reduces to
\[
 x^2=\frac w4+\frac{w\log w}{w-1}.
\]
By the mean value theorem the quotient $\log w/(w-1)$ equals $1/\xi$ for $\xi$ strictly between $1$ and $w$. Since $0<w/\xi\le\max(1,w)\le2$, the right side lies in $(0,1/2+2]\subset(0,4)$ and tends to $5/4$ at $1$. Both roots are simple since at a zero $F_x=xB(1/w-1)$. Hence $C=2$ except at $1$, where $C=0$. This example is supplementary, not a separate formal claim.
\newpage
\section{The sharp one-term bound}\label{sec:sharp}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $B(x)=c e^{-(x-\mu)^2/(2t)}$, where $t>0$. If $ca\ge0$, the summands cannot cancel. Assume $ca<0$. At a zero, \eqref{eq:deriv} and $B'/B=-(x-\mu)/t$ give the stationarity condition
\begin{equation}\label{eq:one}
 (w-t)x=w\mu.
\end{equation}
Put $J_0(w)=\log|c/a|+\half\log w+w/8$. If $\mu=0$, either $x=0$ or $w=t$. In the first case the magnitude equation is $J_0(w)=0$. In the second the two Gaussians have the same spatial factor, so cancellation again requires $J_0(t)=0$. Since $J_0'(w)=1/(2w)+1/8>0$, there is at most one interior event, whether or not $0\in J$.

\smallskip\noindent\emph{Only one side of the pole can contribute.}
Suppose $\mu\ne0$. Then $w\ne t$ and $x=\mu w/(w-t)$. Since $x-\mu=\mu t/(w-t)$, we obtain
\[
 \frac{x^2}{2w}-\frac{(x-\mu)^2}{2t}=\frac{\mu^2}{2(w-t)}.
\]
Thus $w>0$, $w\ne t$ is an interior event if and only if $\mu w/(w-t)\in J$ and
\begin{equation}\label{eq:G}
 G(w):=J_0(w)+\frac{\mu^2}{2(w-t)}=0.
\end{equation}
Sufficiency uses $ca<0$ to restore the sign and \eqref{eq:one} to restore stationarity. Each term in
\[
 G(w)-J_0(t)=\half\log(w/t)+\frac{w-t}{8}+\frac{\mu^2}{2(w-t)}
\]
has the strict sign of $w-t$. Therefore roots are possible only above $t$ if $J_0(t)<0$, only below $t$ if $J_0(t)>0$, and nowhere if $J_0(t)=0$.

\smallskip\noindent\emph{At most two roots on that side.}
Removing the positive denominator in the derivative gives
\begin{align*}
 Q(w)&=2(w-t)^2 G'(w)=(w-t)^2\left(\frac1w+\frac14\right)-\mu^2,\\
 Q'(w)&=(w-t)\left(\frac{w+t}{w^2}+\frac12\right).
\end{align*}
Thus $Q$ decreases strictly on $(0,t)$ and increases strictly on $(t,\infty)$. On the only possible branch $G'$ has at most one zero, so three distinct zeros of $G$ would contradict Rolle's theorem. The spot restriction can only remove solutions.

\smallskip\noindent\emph{Attainment.}
Choose $c=-1$, $a=e^2$, $t=\mu=1$, $L=0$, $R=5$. Then $G(w)=-2+\half\log w+w/8+1/(2(w-1))$ for $w>1$. The following exact signs suffice.
\begin{table}[H]\centering
\caption{Lean verifies the signs, both open brackets and the attaining parameters. The values and stronger margins below are supplementary calculations outside Lean; the middle bound uses $\log 2\le1$.}\label{tab:sharp}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
Variance & Value of $G$ & Bound on $G$\\\midrule
$5/4$ & $5/32+\half\log(5/4)$ & $>5/32$\\
$2$ & $-5/4+\half\log 2$ & $\le-3/4$\\
$16$ & $1/30+\half\log 16$ & $>1/30$\\\bottomrule
\end{tabular*}
\end{table}
Continuity gives roots in $(5/4,2)$ and $(2,16)$. For each, $x=1+1/(w-1)$ lies strictly between $1$ and $5$. Thus both variances qualify, and the upper bound gives equality.
\end{proof}
\newpage
\section{Formal verification}
The comparator matches the two proofs in \texttt{Main} to the statements in \texttt{Challenge.lean} using Lean 4.35.0. The first theorem proves finiteness as well as the bounds. The second gives an example attaining equality.

\begin{table}[H]\centering
\caption{The first two rows name the theorems; the rest list proof ingredients, not additional conclusions.}\label{tab:map}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}\toprule
Mathematical content & Declaration or module under \texttt{src/}\\\midrule
Theorem~\ref{thm:main} (\texttt{Main}, line 5) & \texttt{Sentinel.sentinelBifurcation}\\
Theorem~\ref{thm:sharp} (\texttt{Main}, line 7) & \texttt{Sentinel.oneLegInteriorSharp}\\
Definitions in \S1 & \texttt{Lemmas/SentinelDefs}, lines 14--26\\
Elimination and fixed spots & \texttt{Lemmas/InteriorSplit}, \texttt{Lemmas/FixedSpot}\\
Identity \eqref{eq:wr} on the closure & \texttt{Lemmas/WronskianIdentity}\\
Distinct zeros: $Z(f)\le\bd(m,d)$ & \texttt{Lemmas/DistinctRolle}, \texttt{Lemmas/ZeroBudget}\\
Variance image & \texttt{Lemmas/OffCenterGaps}, \texttt{Lemmas/OffCenterBound}\\
Stability and sampling & \texttt{Lemmas/CompactContinuation}, \texttt{Lemmas/RepresentativeGrid}\\
Signs, brackets and attainment & \texttt{Lemmas/SharpWitness}, \texttt{Lemmas/OneLegAssembly}\\\bottomrule
\end{tabular*}
\end{table}

\subsection*{Scope of the check}
Both proofs passed in plain mode and again with \texttt{lake comparator --paranoid} (both exit codes zero). The first check used \texttt{nanoda} and \texttt{lean-default}; the second also used \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{con-leche} and \texttt{con-ron}. Each theorem depends on exactly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal lemma \texttt{qexp\_zero\_budget} gives $\bd(m,d)$, not the refinement $\bd(k,d)-1$ in \eqref{eq:refined}. Lean checks the signs and brackets, but not the exact evaluations or stronger margins in Table~\ref{tab:sharp}. Figure~\ref{fig:hero} and the literature comparison are also outside Lean.

\begin{table}[H]\centering
\caption{Source inventory. Physical lines include blanks and comments. The first three rows overlap; the external specification is separate.}\label{tab:lines}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrr@{}}\toprule
Scope & Lean files & Lines\\\midrule
\texttt{src/Main.lean} & 1 & 7\\
Local import closure, including \texttt{Main} & 33 & 2,008\\
All of \texttt{src/}, including two files outside the closure & 35 & 2,010\\
\texttt{Challenge.lean} & 1 & 82\\\bottomrule
\end{tabular*}
\end{table}
\noindent The closure omits external packages. The SHA-256 digests cover individual files only.
\begin{center}\small
\begin{tabular}{@{}l@{\quad}l@{}}
Mathlib revision & \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}\\[3pt]
\texttt{Challenge.lean} & \texttt{56042a616042ea194ac974239e757852fa308f4ba3eb7cae5b3080687c746465}\\
\texttt{src/Main.lean} & \texttt{aac708f2530dc29b15768358bf87fb7a781cf8ffe4ecf1f8ed7d366dfbc6d491}
\end{tabular}
\end{center}
{\raggedright
}

\end{document}